\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,hyperref}
\hypersetup{hidelinks,pdftitle={Automaticity of normalized residues for integral three-term recurrences},pdfauthor={Sultan Zhanakhmetov}}
\definecolor{ink}{HTML}{135868}
\newcommand{\head}[1]{\noindent{\color{ink}\small\bfseries S. ZHANAKHMETOV\hfill #1}\par\smallskip\hrule\medskip}
\newcommand{\Z}{\mathbb Z}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\col}[2]{\binom{#1}{#2}}
\newcommand{\lo}[1]{\lfloor #1/p\rfloor}
\begin{document}

\begin{center}
{\LARGE\bfseries Automaticity of normalized residues for\\[3pt] integral three-term recurrences\par}
\medskip
{\large Sultan Zhanakhmetov\par}
\end{center}
\begin{abstract}
We consider integral sequences satisfying a three-term recurrence with
outer coefficients \((n+1)^e\) and \(cn^e\). Under a dilation congruence
and a condition on \(e\) unit values, at most \(e^2\) evaluations determine
the greatest valuation guaranteed by the occurrence of a digit, capped at \(e\).
Minimizing the cost of a partition into single digits and adjacent pairs
gives a bound \(W(N)\le v_p(a_N)\). We prove that \(a_N/p^{W(N)}\)
is \(p\)-automatic modulo every fixed power of \(p\), even when \(W\)
is unbounded. Applications include twelve sporadic Ap\'ery-like sequences
and Hankel determinants of weighted Euler numbers. An explicit family
at 23 attains the bound with an unbounded gain over counting digits
whose sequence values vanish modulo the prime.
\end{abstract}
{\small\textbf{MSC 2020.} 11B85, 11B37, 11A07, 11B65.\\
\textbf{Keywords.} Automatic sequences, valuations, Ap\'ery numbers.}
\section*{1. Main theorem}
Let \(p\) be prime, \(1\le e\le p\), \(a_{-1}=0,\ a_0=1\), and \(a_n\in\Z\).
Suppose \(Q\in\Z[x]\), \(c\in\Z\), and for \(n\ge0\)
\begin{equation}
 (n+1)^e a_{n+1}=Q(n)a_n-c n^e a_{n-1}.
\end{equation}
Assume the following two conditions.
\begin{itemize}
\item[$(i)$] For \(m\ge0,\ s\ge1\), \(a_{p^s m}\equiv a_{p^{s-1}m}\pmod{p^s}\).
\item[$(ii)$] There is a set \(J\subseteq\{0,\ldots,p-1\}\) of size \(e\)
with \(p\nmid a_j\) for each \(j\in J\).
\end{itemize}
Use \(v_p(0)=+\infty\). For each digit \(d\), define
\begin{equation}
 w_d=\min\left(e,\ \min_{\substack{j\in J\\0\le r<e}}
 v_p(a_{p^r(pj+d)})\right).
\end{equation}
Let \(W(N)\) be the minimum cost of partitioning its base-\(p\) digits
into singletons of cost \(w_d\) and adjacent pairs of cost \(e\).
By dilation all tests for digit zero are units, so \(w_0=0\).
\par\medskip\textbf{Theorem 1.} For every \(N\ge0\), \(v_p(a_N)\ge W(N)\).
For every fixed \(k\ge1\), \(a_N/p^{W(N)}\bmod p^k\) is \(p\)-automatic.
For each digit the exact characterization is
\begin{equation}
 w_d=\min\left(e,\ \min_{N\ \mathrm{containing}\ d} v_p(a_N)\right).
\end{equation}
The weights are optimal individually. The number zero is written with one zero. Thus the weights are independent
of the choice of \(J\). The cap in (3) matters. No optimality of \(W\)
among arbitrary word-dependent bounds is asserted.

Here \(p\)-automatic means computable by a finite automaton with output
reading the usual base-\(p\) expansion from the most significant digit.
We allow leading zeros, which leave the optimum unchanged.

\newpage
\head{DIGIT BOUNDS AND PRIOR WORK}

\section*{2. What the normalization detects}
Call \(d\) bad when \(p\mid a_d\). Already (1) and (i) imply
\(a_{pn+d}\equiv a_na_d\bmod p\). Indeed the shift by \(pn\) disappears
modulo \(p\), the previous value at the start of the block is killed by
\((pn)^e\), and the denominators up to digit \(p-1\) are units.
Thus \(w_d>0\) exactly for bad digits. Write \(D(N)\) for their number
with multiplicity. If \(e\ge2\), every part costs at least the number
of bad digits it covers, so \(W(N)\ge D(N)\).

\textbf{Example 2 (proved in Section 8).}
Consider the Legendrian Ap\'ery-like sequence
\[
 G_n=\sum_{j=0}^n4^j\binom{2j}j\binom{2n-2j}{n-j}^{\!2},\qquad (G_0,G_1,G_2,G_3)=(1,12,164,2352).
\]
At \(p=23\), take the word \(B=(7,7,0,11)\), with 11 a single digit.
Let \(N_m\) have word \(B((1,0)B)^{m-1}\) for \(m\ge1\), using concatenation.
Then
\[
 D(N_m)=3m,\quad W(N_m)=v_{23}(G_{N_m})=4m,\qquad
 23^{-4m}G_{N_m}\equiv11\cdot2^{m-1}\pmod{23}.
\]
Every fixed ordinary precision eventually returns zero on this family.
One normalized digit continues to certify the exact valuation.

\textbf{Corollary 3.} For fixed \(j\ge0\), the inputs on which
\(v_p(a_N)-W(N)=j\) form a regular language in base \(p\).
The same holds with equality replaced by a lower bound.

\textit{Proof.} At precision \(j+1\) select the outputs divisible by
\(p^j\), excluding zero for equality. This also treats \(a_N=0\).
\hfill\(\square\)

\subsection*{Relation to earlier work}
Delaygue [3, Theorem 2] proves the digit count bound under hypotheses on
a Laurent polynomial and a differential operator. The comparison above
is numerical wherever both results apply. Malik and Straub [2] and
Straub [1] supply Lucas and stronger dilation congruences for the sporadic
examples. Gessel--Lucas congruences already describe the first correction
to a single digit. Section 6 explains the resulting overlap.

Rowland and Yassawi [4] and Beukers [6] construct finite descriptions at
fixed precision. Straub [5, Section 3] uses scaling schemes to track
valuations up to a chosen precision. To divide by \(p^{W(N)}\) directly
from an ordinary residue would require precision \(k+W(N)\).
Section 4 instead propagates two integral coordinates at bounded precision.
The output retains any excess valuation, so it need not be a unit.

Pineda Montoya [7] gives an exact two-solution transfer and integral
rescalings for long offsets. These recover the stride estimates in the
overlapping cases, as detailed in Section 5. We give an independent
interpolation proof for arbitrary \(e\) and use the estimates to determine
digit weights and construct the normalized automaton.
\newpage
\head{TRANSFER AND INTERPOLATION}
\section*{3. Integral transfer matrices}
Put \(P=p^r\). We construct a matrix over \(\Z_p\langle x\rangle\), the
ring of series whose integral coefficients tend to zero, satisfying
\begin{equation}
 \col{(n+1)^e a_{P(n+1)}}{a_{P(n+1)-1}}=
 T_r(n)\col{a_{Pn}}{n^e a_{Pn-1}},\qquad
 T_0(x)=\mat{Q(x)}{-c}{1}{0}.
\end{equation}
Assume (4) at scale \(r\). Set \(R_1(t)=T_r(t)\), and for \(1\le i<p\) put
\[
 R_{i+1}(t)=T_r(t+i)\operatorname{diag}((t+i)^{-e},(t+i)^e)R_i(t).
\]
These matrices have integral series at zero converging on \(p\Z_p\).
Indeed translation of a restricted series by an integer preserves
integrality and convergence by the binomial theorem, and \(i\) is a unit.
At \(t=pn\) the product through \(i\) steps sends
\((a_{pPn},p^en^ea_{pPn-1})^{\mathsf T}\) to
\(((pn+i)^e a_{P(pn+i)},a_{P(pn+i)-1})^{\mathsf T}\).
Thus, writing \(R_p=\mat A B C D\), the next matrix is
\begin{equation}
 T_{r+1}(x)=\mat{A(px)/p^e}{B(px)}{C(px)}{p^eD(px)} .
\end{equation}
For every \(j\in J\), the first row at \(n=j\) shows
\(A(pj)a_{pPj}\equiv0\bmod p^e\). The second factor is a unit by
dilation. Modulo \(p^e\), \(A(px)\) has degree at most \(e-1\).
Evaluation at the \(e\) distinct residues in \(J\) is invertible over
\(\Z/p^e\Z\), since the Vandermonde determinant is a unit. Therefore
\(A(px)\) is coefficientwise divisible by \(p^e\). For degree \(i\ge e\)
all entries of the new matrix have coefficients divisible by \(p^{i-e}\).
This proves (4) by induction.

\subsection*{Testing a digit}
For \(d>0\) write
\(\mat{\alpha}{\beta}{\gamma}{\delta}=
\operatorname{diag}((pn+d)^{-e},1)R_d(pn)\).
For \(d=0\) take \(\alpha=1,\beta=0\) and use only the first row. Then
\begin{equation}
 a_{P(pn+d)}=\alpha(n)a_{pPn}+p^e\beta(n)n^ea_{pPn-1}.
\end{equation}
The coefficients of degree \(i\) in these entries are multiples of \(p^i\).
Dilation stabilizes \(a_{p^r m}\bmod p^e\) from \(r=e-1\) onwards.
Thus (2) applies at every scale, and (6) gives
\(p^{w_d}\mid\alpha(j)\) for every \(j\in J\).
The same Vandermonde argument, reducing first modulo \(p^{w_d}\),
gives \(f=\alpha/p^{w_d}\in\Z_p\langle n\rangle\). In particular no
assumption on the derivative of \(Q\) is required.
\newpage
\head{NORMALIZATION AND FINITE PRECISION}
\section*{4. Normalization and finite precision}
For \(s=W(\lo n)\), set \(t=W(n)-s\). The last part of a partition gives
\[
 W(pn+d)=s+\ell,\qquad \ell=\min(t+w_d,e).
\]
The new increment is \(\ell-t=\min(w_d,e-t)\), so it lies in \([0,e]\)
by induction from zero. Define
\[
 X_r(n)=p^{-W(n)}a_{Pn},\qquad
 Y_r(n)=p^{-W(\lo n)} n^e a_{Pn-1}.
\]
Let \((X,Y)=(X_{r+1}(n),Y_{r+1}(n))\) and
\((X',Y')=(X_r(pn+d),Y_r(pn+d))\).
Substitution into both rows gives
\begin{align}
 X'&=p^{t+w_d-\ell}fX+p^{e-\ell}\beta Y,\\
 Y'&=\begin{cases}(pn+d)^e(\gamma X+p^{e-t}\delta Y),&d>0,\\
 p^{e-t}Y,&d=0.\end{cases}
\end{align}
All exponents are nonnegative. Starting at \((1,0)\) at stride \(p^L\)
for a word of length \(L\), read from left to right, decreasing the scale
by one each time. The output \(X_0(N)\) is integral. Every part covering
a specified digit \(d\) costs at least \(w_d\). Conversely, if \(w_d<e\)
and \(d>0\), a minimizing test index in (2) contains \(d\) and attains
that valuation. For \(d=0\) use \(N=0\). This proves (3).

\subsection*{Recovering the coefficients lost in division}
Fix the output precision \(k\). We will update stride matrices without
increasing the working precision \(K=k+e\) at each step. All matrix
coefficients in the rest of this section are stored modulo \(p^K\).
For \(r\ge1\), (5) gives degree less than \(K+e\) after reduction.
At \(r=0\) we use the whole initial polynomial, whatever its degree.
Translation by \(i\) uses the full reduced polynomial before any truncation,
since a high power can contribute to a constant term.

Compute \(R_p(t)\) modulo \((p^K,t^{K+e})\), using the Taylor expansions
of the unit denominators at zero. In (5) the coefficient of \(x^i\)
in the new upper left entry is \(p^{i-e}[t^i]A(t)\). For \(i\ge e\)
this needs no extra precision, and it vanishes modulo \(p^K\) for
\(i\ge K+e\). The other entries are known in full. The only missing
data are the first \(e\) coefficients of the upper left entry.
Denote this entry by \(A_*\). Write \(B_*,C_*,D_*\) for the other
three entries in row order. Set \(u_i=a_{pPi}\), \(v_i=a_{pPi-1}\).
For \(0\le i\le\max J\), start at \(v_0=0\) and compute
\[
 v_{i+1}=C_*(i)u_i+D_*(i)i^e v_i,\qquad
 A_*(j)=\frac{(j+1)^e u_{j+1}-B_*(j)j^e v_j}{u_j}\quad(j\in J).
\]
Subtract the known high terms and interpolate the missing coefficients.

The second row contains no unknown coefficients, so \(v_i\) is obtained
without dividing by \(u_i\) at any intervening nonunit. Only the interpolation
nodes require division, and their denominators are units by (i).

\newpage
\head{FINITE STATE CONSTRUCTION}

\subsection*{Why the tables become periodic}
The only outside data used to form \(T_{r+1}\) from \(T_r\) are
\[
 \big(a_{p^{r+1}i}\bmod p^K\big)_{0\le i\le 1+\max J}.
\]
For each \(i\) this vector entry is constant from \(r+1\ge K-1\) onwards
by (i). The finitely many required initial values are computable by (1)
over the integers, before reduction. Hence beyond a finite prefix the
matrix update is one fixed function on the finite set of reachable
reduced polynomial matrices. Iterating until a repetition gives a
preperiod and a period. This argument imposes no bound on the length
of the input word.

\subsection*{A digit as a map of a finite set}
Take the state space
\[
 \mathcal S=(\Z/p^k\Z)^2\times\{0,\ldots,e\}\times\Z/p^K\Z
\]
with coordinates \(X,Y,t,n\bmod p^K\). For each scale and digit the
partial products \(R_d(pn)\) are evaluated modulo \(p^K\), using only
units as denominators. Division by \(p^{w_d}\) in \(f\) is well-defined
modulo \(p^{K-w_d}\), which suffices for (7). The divisibility proved
in Section 3 holds for every residue representative. The updates
of the other two coordinates are \(t\mapsto\ell-t\) and
\(n\mapsto pn+d\bmod p^K\). Thus the digit maps \(F_{r,d}\) on
\(\mathcal S\) are ultimately periodic in \(r\), simultaneously for all digits.

\subsection*{Eliminating dependence on the remaining length}
A left-to-right evaluation would need to know the suffix length in advance.
Instead read from the right. For a suffix of length \(r\) store its
left-to-right composite \(C\colon\mathcal S\to\mathcal S\), initially the
identity, and the class of \(r\) (exact below the preperiod, cyclic
thereafter). Prepending \(d\) updates
\[
 (C,[r])\longmapsto(C\circ F_{r,d},[r+1]).
\]
This is a finite automaton. At the end return the first coordinate of
\(C(1,0,0,0)\). For each possible output the accepted reversed words
form a regular language. Reverse its arrows and exchange initial and final
sets, determinize by the subset construction and take the product over
outputs. Exactly one output is selected on each standard expansion.
This proves Theorem 1. \hfill\(\square\)

\textbf{Scope.} The two coordinates carried modulo \(p^k\) do not imply
a two-dimensional linear digit scheme. The increment, prefix residue,
scale class and suffix maps all enter the construction. We claim
effectivity, with no assertion of minimal state complexity.

\newpage
\head{COMPARISON WITH PINEDA MONTOYA}

\section*{5. The two responses and the stride matrix}
We give the dictionary with Pineda Montoya [7, Sections 2 and 17].
Write \(U_i(T),V_i(T)\) for his \(U_i(T),W_i(T)\), reserving \(W\)
for our digit bound. The shifted recurrence has coefficients evaluated
at \(T+i\). Its principal solution has \(U_0=1,\ U_{-1}=0\).
The boundary solution has \(V_0=0,\ V_1=(1+T)^{-e}\) and uses the
recurrence for \(i\ge1\). In our case \(R(T)=cT^e\), so [7, (2.7)] reads
\[
 a_{N+i}=U_i(N)a_N-cN^e V_i(N)a_{N-1}.
\]
Indeed the two sides agree at offsets zero and one and obey the same
recurrence thereafter. This is also an identity of transfer rows for
arbitrary initial data. With \(P=p^r\) it gives exactly
\begin{equation}
 T_r(x)=\begin{pmatrix}
 (x+1)^eU_P(Px)&-cP^e(x+1)^eV_P(Px)\\
 U_{P-1}(Px)&-cP^eV_{P-1}(Px)
 \end{pmatrix}.
\end{equation}
To see that the identity holds as rational functions, start at the
symbolic index \(Px\) with two independent initial values. Apply the
one-step recurrence \(P\) times, rescaling the input and output as in (4).
Grouping the steps in blocks of \(p\) produces exactly (5). This argument
avoids identifying a matrix solely from its action on a single sequence.

\subsection*{What follows from the integral rescaling theorem}
For the twelve rows in Section 6, [7, Theorem 17.1] gives, for \(t=p^w\),
\(K=ti+l,\ 0\le i<p,\ 0\le l<t\), in \(\Z_p[[Z]]\),
\[
 U_K(tZ)\equiv a_l U_i(Z),\qquad
 t^e V_K(tZ)\equiv a_l a_{t-1} V_i(Z)\pmod p.
\]
In particular, setting \(t=K=P\) gives integral formal series for the
top row of (9). There is a further point in passing to restricted series.
For \(r\ge1\) both entries in that row have a common denominator dividing
\[
 H(x)=\prod_{j=1}^{P-1}(1+Px/j)^e
\]
up to a nonzero rational constant. Indeed the recurrence introduces
at most \(\prod_{j=1}^P(Px+j)^e\), and the last factor cancels up to a
constant. As \(p\mid P/j\) in \(\Z_p\) for \(j<P\), both \(H\) and
\(1/H\) are restricted integral series. Multiplying the formal integral
entries by \(H\) thus gives integral polynomials. This proves restricted
integrality. The bottom row follows in the same way at offset \(P-1\).

\newpage
\head{COEFFICIENT BOUNDS AND APPLICATIONS}

\textbf{Coefficient estimates.} In fact the exact decay used in Section 4
also follows on this overlap. For \(1\le i<p\), set \(K=iP,\ t=P\)
in the rescaling theorem and substitute \(Z=px\). It follows that
\[
 U_{iP}(Ppx),\qquad P^eV_{iP}(Ppx)
\]
have coefficients of degree \(j\) divisible by \(p^j\). For offset
\(iP-1\) use the same \(t\), with upper digit \(i-1\) and remainder \(P-1\).
These are precisely the entries of the partial transfer in (6), up to
the factor \(-c\) in the second column. For the full stride \(P\) the
bottom row of (9) has the same decay by taking \(t=P/p\) at \(K=P-1\).
To recover the top row estimate, express \(T_r\) by (5) at stride \(P/p\).
All four entries of \(T_{r-1}\) are restricted integral series by the
preceding argument, so the product before division has coefficients
in \(p^j\Z_p\) after substitution. This yields \(p^{j-e}\) for the first
entry when \(j\ge e\), just as in Section 3.

\textbf{Scope of the comparison.} The second coordinate in (7)--(8)
is a scaled preceding value of the original solution. The boundary
solution is a coefficient of its transfer. Neither is the logarithmic
column of [7]. The formal Frobenius matrices of [7, Theorem 16.2 and
Proposition 16.4] use the generating variable. Equation (9) concerns the
index variable. Theorem 17.2 there treats general offsets with boundary
corrections. Remark 17.1a extends the rescaling argument under hypotheses
including integrality of the canonical coordinate for the indicated
recurrence types. Section 3 uses only (1), (i) and (ii).

Theorem 14.1 and Proposition 14.1a of [7] determine minimal dimensions for
ordinary reductions at precisions three and two. Lemma 14.5 uses the
values \(a_{pt+d}-a_da_t\) in computing the section module.
Our interpolation uses some of the same evaluations, for a different
purpose. It bounds a digit uniformly over all positions and prefixes.
The remaining steps are to pair digits, recover coefficients lost in
division and obtain a finite output map at variable effective precision.
No result of [7] is required to prove Theorem 1.

\subsection*{A direct consequence at precision two}
For the six quadratic sporadic rows, [1, Theorems 1.1 and 1.3] or
[7, Theorem 1.2(i)] give
\(a_{pj+d}\equiv(a_d+pj U_d'(0))a_j\bmod p^2\).
Thus \(w_d=2\) exactly when \(p^2\mid a_d\) and
\(U_d'(0)\equiv0\bmod p\). Indeed take \(j=0\) and a nonzero unit
index, then use dilation for higher positions. This local criterion
is already implicit in the earlier congruences.
\newpage
\head{APPLICATIONS}
\section*{6. Constant terms and sporadic sequences}
For an integral Laurent polynomial \(\Lambda\), the sequence
\(a_n={\rm CT}\,\Lambda^n\) satisfies the dilation hypothesis.
Indeed \(\Lambda(\mathbf x)^p\equiv\Lambda(\mathbf x^p)\bmod p\).
Each further raising to the \(p\)-th power increases the guaranteed
precision by one, by binomial expansion. Raise both sides to the power
\(m p^{s-1}\) and take constant terms. This does not require a condition
on the Newton polytope. If \(p\nmid c\), no consecutive pair among
\(a_0,\ldots,a_{p-1}\) vanishes modulo \(p\), since (1) would propagate
two zeros backwards to \(a_0\). Thus \(p\ge 2e-1\) suffices for the unit test.

For the following sporadic sequences [1,2] take
\(Q(n)=(2n+1)^{e-2}(a n(n+1)+b)\). Straub [1, Theorem 1.1] gives the
stronger dilation exponent \(2s\) for these sequences, and Theorem 1.2
gives Lucas congruences. The theorem applies for \(p\ge5,\ p\nmid c\).
\begin{center}
\begin{tabular}{crrr|crrr}
\toprule
\(e=2\)&\(a\)&\(b\)&\(c\)&\(e=3\)&\(a\)&\(b\)&\(c\)\\
\midrule
A&7&2&$-8$&$\alpha$&10&4&64\\
B&9&3&27&$\gamma$&17&5&1\\
C&10&3&9&$\delta$&7&3&81\\
D&11&3&$-1$&$\epsilon$&12&4&16\\
E&12&4&32&$\zeta$&9&3&$-27$\\
F&17&6&72&$\eta$&11&5&125\\
\bottomrule
\end{tabular}
\end{center}
Only \((\eta,5)\) is excluded by this sufficient condition. The three
additional Cooper recurrences have a different last coefficient and are
outside this statement. By Lucas, positive weights occur exactly at the
bad digits. For \(e=2\), only \(r=0\) is needed in (2), and for \(e=3\)
only \(r=0,1\), since subsequent dilations preserve the required precision.

\textbf{Corollary 4.} For the twelve rows above at the stated primes,
Theorem 1 and Corollary 3 hold by [1] and the unit test. In particular the bound includes every
occurrence counted by the digit count \(D\). For a Laurent polynomial
representation with the origin as sole interior lattice point, the
operator test in [3] can also give the count bound. We use no such
representation for the table.
\textbf{Proposition 5. Central digit for the Ap\'ery numbers of \(\zeta(2)\).}
For sequence D, \(b_n=\sum_{j=0}^n\binom nj^2\binom{n+j}j\).
Suppose \(p\equiv3\bmod4\), \(p\ge7\), and \(h=(p-1)/2\). Put \(u=p/2\) and
\[
 F(X,Y,Z)=\sum_{j=0}^h\frac{(1/2+X)_j(1/2+Y)_j(1/2+Z)_j}{(j!)^3}.
\]
Here \((x)_j\) denotes the rising factorial.
Then \(b_h=F(-u,-u,u)\). We have \(F(-u,-u,-u)=0\) by pairing
\((-1)^j\binom hj^3\). Also \(F(-u,u,0)=0\) by integrating
\(P_h(1-2x)={}_2F_1(-h,h+1;1;x)\) against
\(dx/(\pi\sqrt{x(1-x)})\) on \((0,1)\): the moments are
\((1/2)_j/j!\) and the polynomial is odd under reflection. On
\((p\Z_p)^3\) symmetry gives \(F\equiv T+L(X+Y+Z)\bmod p^2\).
The two zeros imply \(T\equiv3uL\equiv0\bmod p^2\), hence \(p^2\mid b_h\).
\newpage
\head{THE CENTRAL WEIGHT AND COUNTEREXAMPLES}
To extend this calculation to all prefixes, start the shifted recurrence
\[
 (x+i+1)^2 f_{i+1}(x)=Q(x+i)f_i(x)-c(x+i)^2 f_{i-1}(x),
 \qquad f_{-1}=0,\quad f_0=1
\]
with \(c=-1\) and \(0\le i<h\). The denominators are units on \(p\Z_p\).
The initial value omitted from the actual recurrence has multiplier
\(x^2\), so \(b_{pn+h}\equiv f_h(pn)b_{pn}\bmod p^2\).
For the reverse direction, \(c^i b_{p-1-i}\) satisfies the same recurrence
at \(x=-p\): substitute \(p-1-i\) into (1) and use \(Q(-1-z)=Q(z)\).
The omitted term is again zero modulo \(p^2\). Thus
\[
 f_h(-p)b_{p-1}\equiv c^h b_h\equiv0\pmod{p^2}.
\]
Here \(b_{p-1}\equiv1\bmod p\), since \(\binom{p-1+j}{j}\)
is divisible by \(p\) for \(1\le j<p\). Together with \(f_h(0)=b_h\)
this gives \(p\mid f_h'(0)\) and \(p^2\mid b_{pn+h}\) for all \(n\).
Dilation modulo \(p^2\) for this sequence follows even without [1]:
in \(b_{pn}\) terms with \(p\nmid j\) vanish modulo \(p^2\), and
\(\binom{pu}{pv}\equiv\binom uv\bmod p^2\) follows by writing
\((1+x)^p=1+x^p+pR(x)\) with \(R\) supported in degrees \(1,\ldots,p-1\)
and extracting degree \(pv\) in its \(u\)-th power.
Thus \(w_h=2\). Runs of lengths \(l_i\) of this digit alone guarantee
at least \(2\sum_i\lceil l_i/2\rceil\), by decreasing all other weights to zero.

\section*{6.1. Why the single-digit test fails}
For each row \(v_p(a_d)=2\), but \(v_p(a_{p+d})=1\). A singleton rule
\(\min(v_p(a_d),2)\) with pair cost 2 would predict at least 2.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Sequence&\(p\)&\(d\)&\(a_d/p^2\bmod p\)&\(a_{p+d}/p\bmod p\)\\
\midrule
Legendrian \(G\) with \((32,12,256)\)&31&4&5&3\\
Franel A&67&23&53&46\\
Zagier C&103&65&77&16\\
Ap\'ery \(\gamma\) for \(\zeta(3)\)&17&3&5&5\\
\bottomrule
\end{tabular}
\end{center}

The table is reproducible from the convolution in Section 2 and the
sums \(\sum_j\binom nj^3\), \(\sum_j\binom nj^2\binom{2j}j\),
\(\sum_j\binom nj^2\binom{n+j}j^2\), respectively, with \(0\le j\le n\).
In each row \(p+d\) has digits \(1,d\), with \(a_1\) a unit. Thus the
failure persists if the pair cost is raised to \(e=3\) in the last row.
The test (2) gives \(w_d=1\) in every row by (3).

\newpage
\head{THE LEGENDRIAN SEQUENCE}

\section*{7. A dilation estimate for \(G\)}
We prove the arithmetic input for the example in Section 2.
Let \(p\ge5\), \(h=(p-1)/2\) and \(H_j=\sum_{i=1}^j1/i\).
With
\(H(z)=\sum_{n\ge0}G_n(z/16)^n\), convolution gives
\[
 H(z)=(1-z)^{-1/2}{}_2F_1(1/2,1/2;1;z).
\]
Substituting \((1-z)^{1/2}H\) into the hypergeometric equation gives
\(z(1-z)^2H''+(1-z)(1-3z)H'+(z-3/4)H=0\). Hence
\[
 (n+1)^2G_{n+1}=(32n^2+32n+12)G_n-256n^2G_{n-1}.
\]

The recurrence has \(e=2\) and unit \(c=256\). By Pfaff's transformation
\[
 H(z)=(1-z)^{-1}{}_2F_1(1/2,1/2;1;z/(z-1)).
\]
Expanding the right side gives the alternating sum below. We will use
the extra precision in the following estimate at \(p=23\).

\textbf{Lemma 6.} \(G_{mp^s}\equiv G_{mp^{s-1}}\bmod p^{s+1}\)
for \(m\ge0,\ s\ge1\).

\textit{Proof.}
Let \(U(x)=2-x-x^{-1}\) and \(\Lambda=16-U(x)U(y)\).
Since \({\rm CT}\,U(x)^j=\binom{2j}{j}\), the Pfaff expansion above gives
\[
 {\rm CT}\,\Lambda^n=\sum_{j=0}^n(-1)^j\binom nj16^{n-j}\binom{2j}j^2=G_n .
\]
This is the representation in Gorodetsky [8, Section 5]. Write
\(q_p(a)=(a^{p-1}-1)/p\) for \(p\nmid a\).
We first show \(G_p\equiv12\pmod{p^2}\). The two endpoints contribute
\(16^p-4\) modulo \(p^2\), since
\(\binom{2p}p=2\prod_{i=1}^{p-1}(1+p/i)\equiv2\pmod{p^2}\)
by pairing \(i,p-i\). The other terms give
\[
 G_p\equiv16^p-4-16p\sum_{j=1}^h\frac{\binom{2j}j^2}{j16^j}\pmod{p^2},
\]
using \((-1)^j\binom pj\equiv-p/j\bmod p^2\) and \(p\mid\binom{2j}j\)
for \(h<j<p\). Modulo \(p\) the summand equals
\((-1)^j\binom hj\binom{h+j}j/j\) by the two rising factorials.
The sum of the latter terms equals \(-2H_h\) exactly: compare constants at zero in
\[
 \frac1z\prod_{i=1}^h\frac{i-z}{i+z}
 =\frac1z+\sum_{j=1}^h\frac{(-1)^j\binom hj\binom{h+j}j}{z+j},
\]
whose residues match and whose two sides vanish at infinity.
Expanding \(2^p-2\) gives
\(2q_p(2)\equiv\sum_{i=1}^{p-1}(-1)^{i-1}/i\equiv-H_h\bmod p\).
Hence the sum is \(4q_p(2)\equiv q_p(16)\), proving the claim.

Put \(L=\Lambda(x^p,y^p)\) and \(R=(\Lambda^p-L)/p\), integral by Frobenius.
All coefficients of \(R\) at exponents in \(p\Z^2\) vanish modulo \(p\).
Indeed the support lies in \([-p,p]^2\); at the center use the claim above.
On either vertical edge the coefficient polynomial of \(\Lambda^p\) is
\(U(y)^p\), with outer coefficients \(-1\) and middle coefficient
\(\binom{2p}p\equiv2\bmod p^2\). Horizontal edges are identical by symmetry.
Thus \({\rm CT}(RL^{n-1})\) is divisible by \(p\) for \(n>0\).
In \({\rm CT}(L+pR)^n\) the linear term gains \(2+v_p(n)\) powers of \(p\).
For \(2\le j\le n\),
\[
 v_p\left(p^j\binom nj\right)\ge v_p(n)+j-v_p(j)\ge v_p(n)+2 .
\]
The constant term in the binomial expansion is \(G_n\).
Taking \(n=mp^{s-1}>0\) proves the lemma; \(m=0\) is immediate.
 \hfill\(\square\)

\newpage
\head{SHARPNESS AT 23}

\textbf{Comparison with [3].} The polynomial \(\Lambda\) of Section 7
has Newton polygon \([-1,1]^2\). For \(\theta=z\,d/dz\) the annihilator
of \(\sum G_nz^n\) from the recurrence is
\(\theta^2-z(32\theta^2+32\theta+12)+256z^2(\theta+1)^2\).
Its constant coefficient in \(z\) takes units to units, and the last
coefficient contains \((\theta+1)^2\). Thus [3, Theorem 2] applies
with a type I operator and yields \(D(N)\).
\section*{8. Proof of Example 2}
In this section \(p=23\). Direct computation from the convolution gives
the only bad digits \(7,11,15\), with respective valuations \(1,2,1\).
In particular \(G_{22}\equiv-1\) and \(G_{10}\equiv20\bmod p\).
To check the weight of 11, take \(J=\{0,1\}\). The recurrence gives
\(G_{34}\equiv0\bmod p^2\), so (2) and Lemma 6 give \(w_{11}=2\).
For clarity the other data used below are
\[
\begin{array}{c|rrrr}
 j&10&11&168&253\\\hline
 G_j\bmod23^3&3056&1058&8993&0 .
\end{array}
\]
Each is obtained by summing the integer terms in Section 2.
A pair containing a zero-weight digit can always be split without
increasing the cost. Thus each block contributes \(1+1+2=4\)
and the separators contribute zero.

\textbf{Two entries at arbitrary scale.}
Use precisely the coordinates of Section 4, with no sign change.
Write \(\sigma_r=(-1)^r\). For digit \(d>0\), (6) and the lower row at
\(n=0\) give \(\gamma(0)=G_{Pd-1}\equiv\sigma_r G_{d-1}\bmod p\)
by Lucas. Every entry before division is constant modulo \(p\) as a
function of the prefix. For \(d=1\), \(\beta\equiv-256/\sigma_r\).
Indeed \(\det T_r=256^{P}\) by (5) and the unit-determinant intermediate
diagonal matrices. Its lower right entry is zero modulo \(p\), and
its lower left at zero is \(\sigma_r\). This proves the assertion
also at \(r=0\).

\textbf{Passing through the two sevens.}
Start with state \((X,Y,t)=(u,0,0)\) and prefix \(n\equiv0\bmod p\).
At digit 7 the reduced \(f=\alpha/p\) is affine modulo \(p\), since
higher coefficients are divisible by \(p\) after division. Its values
at 0 and 1 are \(G_{pj+7}/(pG_j)\bmod p\) for \(j=0,1\), by (6)
and Lemma 6. Hence this same affine function works at every scale.
For the second 7, at scale \(r\), we also need \(\beta\). The partial
matrix in (6) has determinant \(256^{7P}/(pn+7)^2\).
As \(\alpha\equiv0\bmod p\), this gives
\(\beta\equiv-256^7/(7^2\sigma_r G_6)\bmod p\), where \(G_6\)
is a unit. The first 7, at scale \(r+1\), gives
\(Y'=7^2\sigma_{r+1}G_6u\bmod p\). The product \(\beta Y'\) entering
the second step is therefore independent of \(r\). Both terms of (7)
at the second 7 now agree with those for the standalone word \(77\),
multiplied by \(u\). The output is \(17u\) since \(G_{168}/p^2\equiv17\),
and \(t=1\).

\newpage
\head{THE SEPARATOR AND COMPUTATIONAL CHECKS}

\textbf{The zero and the central digit.}
Digit zero sends \(Y\) to zero modulo \(p\) and resets \(t=0\)
while preserving \(X=17u\). The prefix now ends in zero.
At digit 11, say at scale \(r\), \(f=\alpha/p^2\bmod p\) has degree
at most two. Its value at the current prefix is its value at zero,
namely \(G_{11P}/p^2\bmod p\). This is 2 if \(r=0\), and zero for
\(r\ge1\) by the entry at 253 and Lemma 6. The new state has
\[
 X'=\begin{cases}11u&r=0,\\0&r>0,\end{cases}
 \qquad Y'=11^2\sigma_r\cdot20\cdot17u,\qquad t'=2
 \quad\text{over }\mathbb F_{23}\text{ for the first two coordinates}.
\]
If the block is final this is the required output. Otherwise digit 1 at
scale \(r-1\) sends the first coordinate to
\[
 (-256/\sigma_{r-1})11^2\sigma_r\cdot20\cdot17u
 =256\cdot11^2\cdot20\cdot17u=2u\quad\text{in }\mathbb F_{23}.
\]
Here \(\ell=2\) and the new increment is zero. The following zero
clears \(Y\) and restores a prefix ending in zero. Induction from \(u=1\)
proves Example 2. In contrast, a separator consisting only of zero
preserves \(X=0\) after the first nonfinal block. The next 7 kills
both coordinates modulo \(p\), since \(t=0\) and \(w_7=1\).
Consequently every word \(B(0B)^{m-1}\) with \(m\ge2\) has strict excess.
\hfill\(\square\)

\subsection*{Reproducibility}
The archive provides standard-library Python scripts. Run each from the
source root with assertions enabled, for example
\texttt{python3 anc/check.py}. They use the unmodified \(Y\) of Section 4.

\textbf{check.py.} For the twelve rows and \(G\), the program tests
\(p=5,7,11,13\), omitting \((\eta,5)\), \(0\le N<p^3\) and
\(k=1,2,3\). It compares 155,469 normalized residues against integer
recurrence values. It also checks 2,020 sequence, prime and index triples
against direct sums, with indices repeated across primes. The four
counterexamples use direct sums. For the outside inputs it uses [1]
for the table and Lemma 6 for \(G\).

\textbf{extended.py.} The first residue for every \(N<p^2\) is compared
with the recurrence for \((A,67)\), \((C,103)\), \((\gamma,17)\), \((G,31)\), \((D,19)\)
and \((\alpha,7)\), giving 16,758 comparisons. The 199 word checks use
the transfer itself. They test the implementation and do not independently
evaluate the large terms. The four small constants are checked by sums.

\textbf{hankel.py.} Fraction-free elimination on scaled integer moments
checks the forty determinants of orders 2 through 41 in Section 9.

\newpage
\head{WEIGHTED EULER NUMBERS}
\section*{9. An application to weighted Euler numbers}
Use the convention \(\operatorname{sech} z=\sum_{j\ge0}E_jz^j/j!\).
Consider the level-one moments from [10] in the scaling
\[
 \mu_j=(j+1)2^{-j}E_j,\qquad
 \mathcal D_n=\det(\mu_{i+j})_{0\le i,j<n},\qquad \mathcal D_0=1.
\]
Here \(W\) is computed for \(G\), which is positive by its convolution. Write \(L_p(N)=2v_p(N!)+8\sum_{j=0}^{N-1}v_p(j!)\).
Let \(e_p(N)\) be the least \(k\ge1\) with nonzero output in Theorem 1,
minus one. The empty sum is zero and the empty product is one.

\textbf{Corollary 7.} For \(p\ge5,\ N\ge0,\ \delta\in\{0,1\}\),
\[
 v_p(\mathcal D_{2N+\delta})=L_p(N)+4\delta v_p(N!)+W(N)+e_p(N).
\]
In particular, for each fixed \(k\ge1\), the set of \(N\) for which the
excess over the first three terms is at least \(k\) is recognized by a
finite automaton.

\textit{Proof.} Set \(c_j=\mu_{2j}\),
\(\Delta_N=\det(c_{i+j})_{0\le i,j<N}\), and
\(\Delta'_N=\det(c_{i+j+1})_{0\le i,j<N}\).
Permuting both rows and columns by parity separates two blocks since all odd
moments vanish. Hence
\[
 \mathcal D_{2N}=\Delta_N\Delta'_N,\qquad
 \mathcal D_{2N+1}=\Delta_{N+1}\Delta'_N .
\]
Dilcher and Jiu [9, (3.22)--(3.24)] give the monic orthogonal polynomials
for \(c_j\), with \(Q_{-1}=0,Q_0=1\):
\[
 Q_{n+1}(y)=(y+2n^2+2n+3/4)Q_n(y)-n^4Q_{n-1}(y).
\]
For the moment functional \(\mathcal L(y^j)=c_j\) put
\(h_n=\mathcal L(Q_n^2)\). Evaluating \(\mathcal L(yQ_nQ_{n-1})\)
in the two orders gives \(h_n=n^4h_{n-1}\). Since \(h_0=1\), the unit
triangular change to the monic basis gives
\(\Delta_N=\prod_{j<N}(j!)^4\).
Append a last row \((1,y,\ldots,y^N)\) to the \(N\) rows
\((c_i,\ldots,c_{i+N})\), \(0\le i<N\).
The determinant divided by \(\Delta_N\) is monic and orthogonal to
\(1,\ldots,y^{N-1}\) by row repetition. At zero this gives
\(Q_N(0)=(-1)^N\Delta'_N/\Delta_N\).
By the recurrence in Section 7, \((N!)^2G_N/16^N\) satisfies the recurrence for \(Q_N(0)\)
with the same initial values \(1,3/4\). Thus
\[
 \mathcal D_{2N}=(-1)^N(N!)^2\frac{G_N}{16^N}\prod_{j<N}(j!)^8,
 \qquad \mathcal D_{2N+1}=(N!)^4\mathcal D_{2N}.
\]
Taking valuations proves the formula. The zero output at precision \(k\)
is equivalent to \(e_p(N)\ge k\). \hfill\(\square\)

\textbf{Example.} Let \(p=7\) and \(N=164=(323)_7\). The only bad
digit is 3, so \(W(N)=4\). The normalized residue modulo \(7^3\)
is \(147=3\cdot7^2\) by (7)--(8), giving \(e_7(N)=2\).
Thus the two determinant valuations at sizes 328 and 329 exceed
their respective factorial contributions by six. In general the factorial
terms can be evaluated by Legendre's formula
\(v_p(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor\).

\newpage
\head{REFERENCES}
\section*{References}
\begingroup\small
\setlength{\parskip}{7pt}
\newcommand{\entry}[1]{\par\hangindent=2.6em\noindent\makebox[2.6em][l]{[#1]}}

\entry{1} A. Straub, \emph{Gessel--Lucas congruences for sporadic sequences},
\href{https://arxiv.org/abs/2301.12248}{arXiv:2301.12248}, Theorems 1.1--1.3.

\entry{2} A. Malik and A. Straub, \emph{Divisibility properties of sporadic Ap\'ery-like numbers},
\href{https://arxiv.org/abs/1508.00297}{arXiv:1508.00297}, Section 2.

\entry{3} \'E. Delaygue, \emph{Arithmetic properties of Ap\'ery-like numbers},
\href{https://arxiv.org/abs/1310.4131}{arXiv:1310.4131}, Sections 1.3--1.4, Theorem 2.

\entry{4} E. Rowland and R. Yassawi, \emph{Automatic congruences for diagonals of rational functions},
\hfill\break\href{https://arxiv.org/abs/1310.8635}{arXiv:1310.8635}, Theorems 2.1 and 3.30.

\entry{5} A. Straub, \emph{On congruence schemes for constant terms and their applications},
\href{https://arxiv.org/abs/2205.09902}{arXiv:2205.09902} (2022), Sections 2--3.

\entry{6} F. Beukers, \emph{\(p\)-Linear schemes for sequences modulo \(p^r\)},
\href{https://arxiv.org/abs/2211.15240}{arXiv:2211.15240}.

\entry{7} S. Pineda Montoya, \emph{Higher Gessel--Lucas congruences and logarithmic columns for the fifteen sporadic Ap\'ery-like sequences},
\href{https://arxiv.org/abs/2612.16252v1}{arXiv:2612.16252v1} (2026),
Sections 2, 14, 16 and 17.

\entry{8} O. Gorodetsky, \emph{New representations for all sporadic Ap\'ery-like
sequences, with applications to congruences},
\href{https://arxiv.org/abs/2102.11839v2}{arXiv:2102.11839v2} (2025), Section 5.

\entry{9} K. Dilcher and L. Jiu, \emph{Hankel determinants of shifted sequences of Bernoulli and Euler numbers},
\href{https://doi.org/10.55016/ojs/cdm.v18i2.73995}{Contrib. Discrete Math. \textbf{18} (2023), no.~2, 146--175}.
Equation numbers follow \href{https://arxiv.org/abs/2105.01880}{arXiv:2105.01880}.
\entry{10} S. Zhanakhmetov, \emph{Non-holonomicity of continued fraction coefficients for binomially weighted Euler numbers},
\href{https://hexagonmath.org/pdf/2612.07923v1}{Hexagon 2612.07923v1} (2026).
\endgroup

\subsection*{Code and AI assistance}
The source archive includes three Python programs under \texttt{anc/}.
They require only the standard library. ChatGPT was used extensively in
developing the arguments, drafting and revising the manuscript, locating
references, and writing and testing the accompanying code.
\end{document}